\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\DeclareMathOperator{\des}{des}
\DeclareMathOperator{\cdes}{cdes}
\DeclareMathOperator{\cyc}{cyc}

\newcommand{\Des}{\operatorname{Des}}
\newcommand{\Symm}{\mathfrak{S}}
\newcommand{\ZZ}{\mathbb{Z}}

\title{Width-$k$ descent differences and cyclic descents: a general formula for Davis's polynomials $G_{n,k}$}
\author{Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}}
\date{December 2, 2026}

\begin{document}
\maketitle

\begin{abstract}
Davis introduced width-$k$ descents and the polynomials
$G_{n,k}(q) = \sum_{\sigma \in \Symm_n} q^{\des_k(\sigma) - \des_{n-k}(\sigma)}$,
conjectured a formula in the coprime case, and asked for a general formula.
We prove that for $1 \le k < n$, with $g = \gcd(k,n)$ and $m = n/g$,
$G_{n,k}(q) = \frac{n!}{(m!)^g} m^g q^{g-k} A_{m-1}(q)^g$,
where $A_{m-1}$ is the Eulerian polynomial. For $g=1$ this is Davis's conjecture.
The proof relates $\des_k - \des_{n-k}$ to step-$k$ cyclic descents, splits $\ZZ/n$
into the $g$ cyclic step-$k$ orbits, and averages over permutations within each orbit.
Every theorem stated in the
paper is formalized in Lean 4 with Mathlib.
\end{abstract}

\section{Introduction}

Let $\Symm_n$ denote permutations of $[n] = \{1,\ldots,n\}$ in one-line notation.
Davis defined the width-$k$ descent set
$\Des_k(\sigma) = \{i \in [n-k] \mid a_i > a_{i+k}\}$
and $\des_k(\sigma) = |\Des_k(\sigma)|$ for $\sigma = a_1\cdots a_n$.
Writing $\des(\sigma) = \des_1(\sigma)$ for the usual descent number, the Eulerian polynomial is
$A_n(q) = \sum_{\sigma \in \Symm_n} q^{\des(\sigma)}$ for $n \ge 1$, with $A_0(q) = 1$;
Davis~\cite{Davis} uses the equivalent generating-function definition and quotes
$F_n^{\des}(q) = A_n(q)$ from MacMahon.
Davis studied
\[
  G_{n,k}(q) = \sum_{\sigma \in \Symm_n} q^{\des_k(\sigma) - \des_{n-k}(\sigma)}.
\]
He conjectured, after checking small cases:

\begin{conjecture}\cite{Davis}
For $1 \le k < n$, if $\gcd(k,n) = 1$, then $G_{n,k}(q) = nq^{1-k}A_{n-1}(q)$.
\end{conjecture}

Davis reports that the conjecture holds for all $n \le 9$ and $1 \le k < n$ with
$\gcd(k,n)=1$, remarks that ``this does not hold more generally, and it would be
interesting to determine if a general formula exists'', and asks \cite{Davis}:
\begin{quote}
For which values of $n,k$ does there exist a closed formula for $G_{n,k}(q)$, and what is the formula?
\end{quote}

Our main result answers the question for all $1 \le k < n$.

\begin{theorem}\label{thm:main}
Let $1 \le k < n$, $g = \gcd(k,n)$, $m = n/g$. Then
\[
  G_{n,k}(q) = \frac{n!}{(m!)^g}\, m^g\, q^{g-k}\, A_{m-1}(q)^g,
\]
as an identity of Laurent polynomials.
\end{theorem}

Since $m \ge 2$, $(m!)^g = m^g\,((m-1)!)^g$, so the coefficient in Theorem~\ref{thm:main} may
equivalently be written as $n!/((m-1)!)^g$. We keep the factored form $\frac{n!}{(m!)^g}m^g$
because it is the one produced by the averaging argument and the one that appears in the Lean
statement (Section~\ref{sec:lean}).

\begin{corollary}\label{cor:davis}
For $1 \le k < n$ with $\gcd(k,n)=1$, $G_{n,k}(q) = n q^{1-k} A_{n-1}(q)$. In particular Davis's conjecture holds.
\end{corollary}

The proof goes through cyclic descents and is elementary. Corollary~\ref{cor:davis} has
already been formalized in Lean by the Omega Institute's \texttt{trureturing} project
\cite{trureturing}, by cyclic re-indexing and the distribution of cyclic descents; our
contribution is the general formula of Theorem~\ref{thm:main}, which answers Davis's question.
We found no earlier statement of Theorem~\ref{thm:main}. Davis's article has a single arXiv
version; the citing works we found (OpenAlex and Semantic Scholar, December 2026;
e.g.~\cite{AdamsEtAl}) do not treat $G_{n,k}$, and the \texttt{trureturing} records treat
only the coprime case. All theorems stated in this paper are formalized in Lean~4
(Section~\ref{sec:lean}).

For comparison, Davis's main enumeration (first established by Sack and \'Ulfarsson, as
Davis notes) is stated for $n = dk + r$ with $0 \le r < k$ and gives
$\sum_{\sigma} q^{\des_k(\sigma)} = M_{n,k} A_{d+1}(q)^r A_d(q)^{k-r}$, where $M_{n,k}$ is the
multinomial coefficient with $r$ parts equal to $d+1$ and $k-r$ parts equal to $d$; it comes
from splitting $\sigma$ into its $k$ linear step-$k$ subsequences. Our formula has a similar
product structure: the $k$ linear subsequences are replaced by the $g = \gcd(k,n)$ cyclic
step-$k$ orbits of $\ZZ/n$, each contributing a factor $m q A_{m-1}(q)$, together with the
coefficient $n!/((m-1)!)^g$ and the shift $q^{g-k}$.

\section{Preliminaries: cyclic descents}

Write permutations as words $a_1\cdots a_n$, and when indices are taken cyclically identify
$[n]$ with $\ZZ/n$ by $i \mapsto i \bmod n$ (so $a_0 = a_n$).
For $w \in \Symm_m$, $m \ge 2$, let
\[
  \cdes(w) = |\{i \in \ZZ/m : w_{i+1} < w_i\}|
\]
with indices modulo $m$ (so $w_{m+1} = w_1$). Define
$\cyc_k(\sigma) = |\{i \in \ZZ/n : a_{i+k} < a_i\}|$.

\begin{proposition}\label{prop:cdes}
For $m \ge 2$,
$\sum_{w \in \Symm_m} q^{\cdes(w)} = m\, q\, A_{m-1}(q)$.
\end{proposition}

This is Petersen's identity $A_m^{(c)}(t) = m A_{m-1}(t)$ \cite[Proposition~1.1]{Petersen},
written in the convention $A_m(q) = \sum q^{\des}$; we include the short proof to keep the
paper self-contained.

\begin{proof}
Cyclic descents are invariant under rotation of positions: rotating $w$ only reindexes
the cyclic set $\{i \in \ZZ/m : w_{i+1} < w_i\}$. Each orbit under rotation has $m$ members
(entries are distinct, so rotations are distinct), and exactly one member $u$ with $u_1 = 1$.
Subtracting $1$ from the entries of $u_2\cdots u_m$ gives a permutation $\tau \in \Symm_{m-1}$
with the same descents, and every $\tau$ arises from exactly one orbit.
No descent occurs at position $1$ because $u_1 = 1$ is smallest, while the cyclic comparison
involving the last and first entries always contributes one. Hence $\cdes(u) = \des(\tau) + 1$,
and $\cdes$ is the same for every rotation in the orbit. Summing over orbits,
\[
  \sum_{w \in \Symm_m} q^{\cdes(w)}
  = \sum_{\tau \in \Symm_{m-1}} m\, q^{\des(\tau)+1}
  = m q \sum_{\tau \in \Symm_{m-1}} q^{\des(\tau)}
  = m q A_{m-1}(q).
\]
\end{proof}

For example, for $m=3$ the words $123, 231, 312$ have one cyclic descent each and
$132, 213, 321$ have two, giving $3q+3q^2 = 3q A_2(q)$.

\section{From width descents to cyclic descents}

\begin{lemma}\label{lem:1}
For $1 \le k < n$ and all $\sigma \in \Symm_n$,
\[
  \des_k(\sigma) - \des_{n-k}(\sigma) = \cyc_k(\sigma) - k.
\]
\end{lemma}

\begin{proof}
Index positions by $\{1,\ldots,n\}$, read modulo $n$, and split them into $i \in [n-k]$
and the remaining $k$ positions.
For $i \in [n-k]$, $a_{i+k} < a_i$ is exactly the width-$k$ descent condition,
so the cyclic count on this part is $\des_k(\sigma)$.
For the remaining positions write $i = n-k+t$ with $t \in [k]$.
Then $i+k \equiv t \pmod n$, and the comparison is $a_t < a_{n-k+t}$.
The width-$(n-k)$ descent at $t$ is $a_{n-k+t} < a_t$, the negation of this
comparison (values are distinct). Hence the $k$ remaining cyclic indicators sum to
$k - \des_{n-k}(\sigma)$. Adding both parts gives $\cyc_k = \des_k + (k - \des_{n-k})$.
\end{proof}

\section{Orbit decomposition}

\begin{lemma}\label{lem:2}
Let $g = \gcd(k,n)$ and $m = n/g$. The map
\[
  \Phi: \{0,\ldots,g-1\} \times \ZZ/m \longrightarrow \ZZ/n, \qquad (r,t) \mapsto r + tk \bmod n
\]
is a bijection with $\Phi(r,t+1) = \Phi(r,t) + k$. Consequently $\cyc_k(\sigma)$ is the sum
of the cyclic descents of the $g$ words $t \mapsto a_{\Phi(r,t)}$, $t \in \ZZ/m$.
\end{lemma}

\begin{proof}
The map is well defined because
$mk = n\cdot(k/g) \equiv 0 \pmod n$, so only $t$ modulo $m$ matters. It is injective: if
$r + tk \equiv r' + t'k \pmod n$, reducing modulo $g$ (which divides $k$ and $n$) gives
$r = r'$; then $n \mid (t-t')k$, so $m \mid (t-t')(k/g)$, and since $\gcd(k/g,m) = 1$,
$t \equiv t' \pmod m$. Both sets have $gm = n$ elements, so $\Phi$ is a bijection, and by
construction $\Phi(r,t+1) = \Phi(r,t) + k$. Re-indexing the cyclic count
$\cyc_k(\sigma) = |\{i \in \ZZ/n : a_{i+k} < a_i\}|$ by $i = \Phi(r,t)$ gives the last claim.
\end{proof}

\section{Averaging over each orbit}

\begin{lemma}\label{lem:3}
For $1 \le k < n$, $g = \gcd(k,n)$ and $m = n/g$,
$\sum_{\sigma \in \Symm_n} q^{\cyc_k(\sigma)} = \frac{n!}{(m!)^g}\,(m q A_{m-1}(q))^g$.
\end{lemma}

\begin{proof}
Note $m \ge 2$, since $g \le k < n$. For a word $w : \ZZ/m \to [n]$ write
$\cdes(w) = |\{t \in \ZZ/m : w(t+1) < w(t)\}|$, and for $\sigma \in \Symm_n$ let
$w_r^\sigma(t) = a_{\Phi(r,t)}$. By Lemma~\ref{lem:2}, $\cyc_k(\sigma) = \sum_r \cdes(w_r^\sigma)$.

For $\alpha = (\alpha_0,\ldots,\alpha_{g-1}) \in (\Symm_m)^g$ let $Q_\alpha$ be the permutation of
positions with $Q_\alpha(\Phi(r,t)) = \Phi(r, \alpha_r(t))$. Then $\sigma \mapsto \sigma \circ Q_\alpha$
is a bijection of $\Symm_n$ and $w_r^{\sigma \circ Q_\alpha} = w_r^\sigma \circ \alpha_r$, so for every $\alpha$, re-indexing $\sigma$ by $\sigma \circ Q_\alpha$ gives
\[
  F := \sum_{\sigma} q^{\cyc_k(\sigma)} = \sum_{\sigma} q^{\cyc_k(\sigma \circ Q_\alpha)} = \sum_\sigma \prod_r q^{\cdes(w_r^\sigma \circ \alpha_r)}.
\]
Summing over the $(m!)^g$ choices of $\alpha$ and exchanging the sums,
\[
  (m!)^g F = \sum_{\sigma} \prod_{r} \sum_{\beta \in \Symm_m} q^{\cdes(w_r^\sigma \circ \beta)}.
\]
Each $w = w_r^\sigma$ is injective. Let $R \in \Symm_m$ be its ranking, so that $w(s) < w(t)$ if
and only if $R(s) < R(t)$. Then $\cdes(w \circ \beta) = \cdes(R \circ \beta)$, and since
$\beta \mapsto R \circ \beta$ is a bijection of $\Symm_m$,
\[
  \sum_{\beta \in \Symm_m} q^{\cdes(w \circ \beta)} = \sum_{\beta \in \Symm_m} q^{\cdes(\beta)}
  = m q A_{m-1}(q)
\]
by Proposition~\ref{prop:cdes}, independently of $w$. Hence
$(m!)^g F = n!\,(m q A_{m-1}(q))^g$. Finally $(m!)^g$ divides $n! = (gm)!$ (the quotient is the
multinomial coefficient counting the ways to distribute the values $1,\ldots,n$ among the $g$
orbits), and $\ZZ[q,q^{-1}]$ has no zero divisors, so we may divide.
\end{proof}

Coprimality is not used in Lemmas~\ref{lem:1}, \ref{lem:2} and~\ref{lem:3}. For $g = 1$ there is a single orbit,
$\Phi(0,t) = tk$, and the argument amounts to re-indexing positions by multiplication by $k$.

\section{Proof of the theorem}

By Lemma~\ref{lem:1},
$G_{n,k}(q) = \sum_\sigma q^{\cyc_k(\sigma) - k} = q^{-k} \sum_\sigma q^{\cyc_k(\sigma)}$.
Applying Lemma~\ref{lem:3},
\[
  G_{n,k}(q) = \frac{n!}{(m!)^g} q^{-k} (m q A_{m-1}(q))^g
  = \frac{n!}{(m!)^g} m^g q^{g-k} A_{m-1}(q)^g,
\]
which is Theorem~\ref{thm:main}. For $g=1$, $m=n$, this is $n q^{1-k} A_{n-1}(q)$,
proving Corollary~\ref{cor:davis}.

Checking against the table in~\cite{Davis}: for $(n,k) = (6,2)$ the formula gives
$180 A_2(q)^2$; for $(6,3)$ it gives $6!$ since $A_1(q) = 1$; for $(9,3)$ it gives
$45360 A_2(q)^3$; for $(6,4)$ it gives $180 q^{-2} A_2(q)^2$; for $(8,2)$ it gives
$1120 A_3(q)^2$. Table~\ref{tab:check} lists, for each entry of the source table, the values of
$g$, $m$, and the coefficient $n!\,m^g/(m!)^g = n!/((m-1)!)^g$; the source table itself lists
only $n = 6, 8, 9$.

\begin{table}
\centering\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|ccc|ccc|ccc}
\toprule
$k$ & $G_{6,k}$ & $g,m$ & coeff & $G_{8,k}$ & $g,m$ & coeff & $G_{9,k}$ & $g,m$ & coeff \\ \midrule
1 & $6A_5$ & 1,6 & 6 & $8A_7$ & 1,8 & 8 & $9A_8$ & 1,9 & 9 \\
2 & $180A_2^2$ & 2,3 & 180 & $1120A_3^2$ & 2,4 & 1120 & $9q^{-1}A_8$ & 1,9 & 9 \\
3 & $720$ & 3,2 & 720 & $8q^{-2}A_7$ & 1,8 & 8 & $45360A_2^3$ & 3,3 & 45360 \\
4 & $180q^{-2}A_2^2$ & 2,3 & 180 & $40320$ & 4,2 & 40320 & $9q^{-3}A_8$ & 1,9 & 9 \\
5 & $6q^{-4}A_5$ & 1,6 & 6 & $8q^{-4}A_7$ & 1,8 & 8 & $9q^{-4}A_8$ & 1,9 & 9 \\
6 & --- & --- & --- & $1120q^{-4}A_3^2$ & 2,4 & 1120 & $45360q^{-3}A_2^3$ & 3,3 & 45360 \\
7 & --- & --- & --- & $8q^{-6}A_7$ & 1,8 & 8 & $9q^{-6}A_8$ & 1,9 & 9 \\
8 & --- & --- & --- & --- & --- & --- & $9q^{-7}A_8$ & 1,9 & 9 \\
\bottomrule
\end{tabular}
\caption{The polynomials $G_{n,k}(q)$ from the table in~\cite{Davis}, with $A_9$ in the
$n=9$ column corrected to $A_8$ as discussed below. The column ``coeff'' is
$n!\,m^g/(m!)^g$, the constant in Theorem~\ref{thm:main}.}
\label{tab:check}
\end{table}

All entries of the source table in~\cite{Davis} agree with the formula except those in
the $n=9$ column. In that column, where the formula requires $A_8 = A_{n-1}$, the source
table prints $A_9$.
The only $n=9$ entries that are correct without this correction are $k=3$ and $k=6$,
where $m=3$ and the factor is $A_2^3$; every other displayed entry in the $n=9$ column
($k \in \{1,2,4,5,7,8\}$) should read $A_8$ in place of $A_9$. This looks like a typographical
slip, since Davis's own conjecture statement correctly uses $A_{n-1}$.
Numerical checks of the formula were run exhaustively for $1 \le k < n \le 9$, and every
check agreed.

\section{Formal verification}\label{sec:lean}

{\sloppy
The results are formalized in Lean 4 with Mathlib \cite{deMouraUllrich,mathlib}
in the files \texttt{Proofs/JIS\_17\_6\_3.lean} and
\texttt{Proofs/JIS\_17\_6\_3\_General.lean} of the repository
\url{https://github.com/wray-lee/oeis-conjectures-lean},
commit \texttt{d528855}, with Lean \texttt{v4.36.0} and Mathlib tag \texttt{v4.36.0}.\par}

In \texttt{JIS\_17\_6\_3.lean}, the conjecture is the statement
\texttt{JIS1763.conjecture} with axiom check \texttt{\#print axioms JIS1763.conjecture}.
In \texttt{JIS\_17\_6\_3\_General.lean}, the general formula is the theorem
\texttt{JIS1763.general}, printed exactly as:

{\footnotesize\ttfamily
theorem general (n k : $\mathbb{N}$) (hk1 : 1 $\le$ k) (hkn : k < n) :\par
\hspace*{2.0em}G n k = ((n.factorial / (n / Nat.gcd k n).factorial \textasciicircum{} Nat.gcd k n *\par
\hspace*{4.0em}(n / Nat.gcd k n) \textasciicircum{} Nat.gcd k n : $\mathbb{N}$) : $\mathbb{Z}$[T;T$^{-1}$]) *\par
\hspace*{3.0em}T ((Nat.gcd k n : $\mathbb{Z}$) - k) * toLaurent (eulerian (n / Nat.gcd k n - 1)) \textasciicircum{} Nat.gcd k n\par
}

The supporting lemmas are stated verbatim (proof terms omitted). In
\texttt{JIS\_17\_6\_3.lean}:

{\footnotesize\ttfamily
theorem cyc\_add\_des ($\sigma$ : Perm (Fin n)) \{k : $\mathbb{N}$\} (hk1 : 1 $\le$ k) (hkn : k < n) :\par
\hspace*{2.0em}cyc $\sigma$ (k : Fin n) + desK n (n - k) $\sigma$ = desK n k $\sigma$ + k\par
theorem cdes\_mul ($\sigma$ M : Perm (Fin n)) (d : Fin n) (hM : $\forall$ j, M (j + 1) = M j + d) :\par
\hspace*{2.0em}cdes ($\sigma$ * M) = cyc $\sigma$ d\par
theorem cdes\_rot (w : Perm (Fin n)) (r : Fin n) : cdes (w * Equiv.addRight r) = cdes w\par
theorem cdes\_L \{q : $\mathbb{N}$\} ($\tau$ : Perm (Fin (q + 1))) : cdes (L $\tau$) = desK (q + 1) 1 $\tau$ + 1\par
theorem phi\_bijective (q : $\mathbb{N}$) :\par
\hspace*{2.0em}Function.Bijective fun p : Fin (q + 2) $\times$ Perm (Fin (q + 1)) => L p.2 * Equiv.addRight p.1\par
theorem sum\_cdes (q : $\mathbb{N}$) (f : $\mathbb{N}$ $\to$ $\mathbb{Z}$[T;T$^{-1}$]) :\par
\hspace*{2.0em}$\sum$ w : Perm (Fin (q + 2)), f (cdes w) =\par
\hspace*{3.0em}((q + 2 : $\mathbb{N}$) : $\mathbb{Z}$[T;T$^{-1}$]) * $\sum$ $\tau$ : Perm (Fin (q + 1)), f (desK (q + 1) 1 $\tau$ + 1)\par
}

In \texttt{JIS\_17\_6\_3\_General.lean}:

{\footnotesize\ttfamily
theorem rank\_perm \{m : $\mathbb{N}$\} (w : Fin m $\to$ Fin n) (hw : Function.Injective w) :\par
\hspace*{2.0em}$\exists$ R : Perm (Fin m), $\forall$ s t, w s < w t $\leftrightarrow$ R s < R t\par
theorem sum\_crow\_comp [NeZero n] \{m : $\mathbb{N}$\} [NeZero m] (w : Fin m $\to$ Fin n) (hw : Function.Injective w) :\par
\hspace*{2.0em}$\sum$ $\beta$ : Perm (Fin m), (T (crow (w $\circ$ $\beta$)) : $\mathbb{Z}$[T;T$^{-1}$]) = $\sum$ $\beta$ : Perm (Fin m), T (cdes $\beta$)\par
theorem cyc\_rows \{g m : $\mathbb{N}$\} [NeZero m] (P : Fin g $\times$ Fin m $\simeq$ Fin n) (d : Fin n)\par
\hspace*{2.0em}(hP : $\forall$ r t, P (r, t + 1) = P (r, t) + d) ($\sigma$ : Perm (Fin n)) :\par
\hspace*{2.0em}cyc $\sigma$ d = $\sum$ r : Fin g, crow (fun t => $\sigma$ (P (r, t)))\par
theorem avg [NeZero n] \{g p : $\mathbb{N}$\} (P : Fin g $\times$ Fin (p + 2) $\simeq$ Fin n) (d : Fin n)\par
\hspace*{2.0em}(hP : $\forall$ r t, P (r, t + 1) = P (r, t) + d) :\par
\hspace*{2.0em}(((p + 2).factorial \textasciicircum{} g : $\mathbb{N}$) : $\mathbb{Z}$[T;T$^{-1}$]) * $\sum$ $\sigma$ : Perm (Fin n), T (cyc $\sigma$ d) =\par
\hspace*{3.0em}(n.factorial : $\mathbb{Z}$[T;T$^{-1}$]) * ($\sum$ $\beta$ : Perm (Fin (p + 2)), T (cdes $\beta$)) \textasciicircum{} g\par
}

{\sloppy
Both files build with \texttt{\#print axioms} reporting only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{native\_decide}
anywhere in either file. The mapping is direct: \texttt{cyc\_add\_des} is Lemma~\ref{lem:1};
Lemma~\ref{lem:2} is proved inside \texttt{JIS1763.general} (where the map
$(r,t)\mapsto r+tk$ is shown bijective), with \texttt{cyc\_rows} supplying the
decomposition identity;
\texttt{rank\_perm}, \texttt{sum\_crow\_comp} and \texttt{avg} together are Lemma~\ref{lem:3};
\texttt{cdes\_rot}, \texttt{phi\_bijective}, \texttt{cdes\_L} and \texttt{sum\_cdes}
prove Proposition~\ref{prop:cdes}. The first file proves Corollary~\ref{cor:davis} directly, independently of the earlier
formalization~\cite{trureturing}
(\texttt{JIS1763.conjecture}, with \texttt{cdes\_mul} doing the re-indexing by multiplication
by $k$); the second proves Theorem~\ref{thm:main} (\texttt{JIS1763.general}) and rederives the
corollary from it. In Lean, permutations act on \texttt{Fin n} (positions and values
$0,\ldots,n-1$), $q$ is the Laurent variable \texttt{T 1}, and the Eulerian polynomial is
\texttt{eulerian m} $= \sum_{\tau \in \Symm_m} X^{\des \tau}$, matching $A_m(q)$ with $X$ in
place of $q$.\par}

\section*{Acknowledgments}

This paper and the accompanying Lean formalization were produced with the assistance
of Claude (Anthropic), an AI system, under the author's direction; every theorem stated
above is checked by the Lean kernel.

\end{document}